\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}
\usepackage{tikz}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\usepackage[noabbrev]{cleveref}
\hypersetup{
  pdftitle={Three-point piercing of one of three cross-intersecting families of translates of a convex quadrilateral},
  pdfauthor={Yiheng Fang}
}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\N}{\mathcal N}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\title{Three-point piercing of one of three cross-intersecting families
  of translates of a convex quadrilateral}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Dol'nikov's three-color conjecture asks whether cross-intersection among
three families of translates of a planar convex set forces one family to
be pierced by three points. We prove the conjecture for convex
quadrilaterals. More precisely, if three finite nonempty families consist
of translates of one fixed convex quadrilateral and any two translates
from different families intersect, then at most three points meet every
translate in one family. The main case is a quadrilateral without parallel
sides, for which each of the three families can contain a disjoint pair.
Cross-intersection constrains how the families can exceed the four width
bounds defined by the sides of the quadrilateral. We combine those
constraints with explicit coverings of the translation vectors by three
reflected copies. For an arbitrary planar compact convex set, the same
piercing bound holds if a family has at most five members. If a family
contains three pairwise disjoint members, three points suffice for the
union of the other two families.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}

A finite set of points \emph{pierces} a family of sets if it meets each
member. For pairwise-intersecting translates of a planar compact convex
set, Karasev's theorem guarantees a piercing by three points
\cite[Theorem~1]{karasev}. A colorful version replaces pairwise
intersection by \emph{cross-intersection}. The families are colors, and
every member of one color meets every member of each other color.
Dol'nikov conjectured that among three such colors of translates of a
fixed planar compact convex set, one can be pierced by three points
\cite[Conjecture~1.1]{jms}.

Jer\'onimo-Castro, Magazinov, and Sober\'on proved the conjecture for
triangles and centrally symmetric sets, and obtained the same bound for
arbitrary planar compact convex sets with four colors
\cite[Theorems~1.2, 1.3, and 1.6]{jms}. Quadrilaterals are the next
polygon class after triangles. A triangle has a single affine type and
three edge directions. A quadrilateral without parallel sides introduces
a fourth width constraint whose relation to the others depends on the
shape. We establish the three-point bound throughout this class.

\begin{theorem}\label{thm:quad}
Let $K\subset\R^2$ be a convex quadrilateral, and let
$\F_1,\F_2,\F_3$ be finite nonempty families of translates of $K$.
If the families are cross-intersecting, then one of them can be pierced
by at most three points.
\end{theorem}

The main case of \cref{thm:quad} is the quadrilateral without parallel
sides. Parallelograms are already covered by the centrally symmetric
result of \cite{jms}, and the coordinate argument in \cref{sec:parallel}
gives a single piercing point for that class. For a trapezoid, we use the
triangle covering lemma of \cite[Lemma~6.1]{jms} and move each covering
translate to respect the additional side of the trapezoid.
Gomez-Navarro and Rold\'an-Pensado proved a two-color, three-point
theorem for bodies of constant width and for bodies sufficiently close
to a disk \cite[Theorem~2.1]{gomez}. Their proof covers translation
vectors contained in a pentagon obtained from common line transversals.
Here the covering regions are controlled by widths in the four
quadrilateral side directions. Mart\'inez-Sandoval and
Rold\'an-Pensado proved that four points pierce the union of all but
one color for arbitrary planar convex translates
\cite[Theorem~3]{mrs}. The general three-color, one-family conjecture
remains open, as does the three-point bound for the union of all but
one color even within the quadrilateral class.

The proof first constrains the widths of each pair of colors.
In each direction normal to a side, at most one color can exceed the width of
$K$. If all three colors contain a disjoint pair, two colors must
therefore exceed the bound in exactly one direction each. The remaining
task is to turn the resulting individual and combined width bounds into
three-translate covers. The geometric construction cuts the region of
translation vectors into pieces and positions the three copies so that
their slanted sides cover the pieces. In the asymmetric cases, a cut can
leave a gap between the copies, and the lower width constraint permits
the left copy to move up and cover that gap.

\section{From cross-intersection to width bounds}\label{sec:widths}

Write $\F_i=\{K+z:z\in X_i\}$, set $L=-K$, and let $D=L-L$.
Two translates $K+z$ and $K+z'$ intersect exactly when $z-z'\in D$.
Also $t\in K+z$ if and only if $z\in L+t$. Thus a cover of $X_i$ by
at most three translates of $L$ gives the desired piercing points,
namely the three shift vectors. Applying an invertible linear map to $L$
and the sets $X_i$ preserves both conditions, and translating $L$
changes neither $D$ nor the collection of its translates.
The covering formulation also appears in \cite[Lemmas~2.1 and 2.2]{jms}.

For a real linear form $f$ and a nonempty compact set $X$, put
$w_f(X)=\max_X f-\min_X f$. If $i\ne j$, cross-intersection gives
$\max_{X_i} f-\min_{X_j} f\le w_f(L)$, since $\max_D f=w_f(L)$.
Adding the inequality with $i,j$ exchanged gives
\begin{equation}\label{eq:cross-width}
 w_f(X_i)+w_f(X_j)\le 2w_f(L).
\end{equation}
This is the width comparison underlying the triangle argument in
\cite[Lemma~6.2]{jms}.

\begin{example}\label{ex:disjoint}
All three colors can contain a disjoint pair, even for a quadrilateral
without parallel sides. Take $K=-L$ with $L$ the convex hull of
\[
 (0,0),\qquad (1,0),\qquad (2/3,2/3),\qquad (0,1).
\]
Put $X_i=\{v_i,-v_i\}$, where
\[
 v_1=(3/5,-3/10),\qquad v_2=(-3/10,3/5),\qquad
 v_3=(7/20,7/20).
\]
The difference body is given by $|x|,|y|,|x/2+y|,|x+y/2|\le1$.
Indeed, the edge directions and supporting bounds are those of
\cref{eq:body} below with $a=b=1/2$. For pairs of distinct colors,
the coordinatewise maxima of the four absolute forms on $v_i\pm v_j$ are
\[
\begin{array}{c|cccc}
 (i,j)& |x| & |y| & |x/2+y| & |x+y/2|\\ \hline
 (1,2)&9/10&9/10&9/20&9/20\\
 (1,3)&19/20&13/20&21/40&39/40\\
 (2,3)&13/20&19/20&39/40&21/40
\end{array}
\]
But $2v_1$ violates the $x$ bound, $2v_2$ the $y$ bound, and
$2v_3$ both slanted bounds. Hence cross-intersection holds while no
color is pairwise intersecting.
\end{example}

\section{Quadrilaterals without parallel sides}\label{sec:nonparallel}

\subsection{Covering criteria}\label{sec:criteria}

An affine normalization, proved in \cref{sec:normal}, gives
\begin{equation}\label{eq:shape}
 L=L_{a,b}=\{(x,y):x,y\ge0,\ p=ax+y\le1,\ q=x+by\le1\},
 \qquad 0<a,b<1.
\end{equation}
The coordinate forms $x,y,p,q$ all have width $1$ on $L$, and
\begin{equation}\label{eq:body}
 D=\{z:|f(z)|\le1 \text{ for } f\in\N\},\qquad \N=\{x,y,p,q\}.
\end{equation}
To see the reverse inclusion in \cref{eq:body}, the face of $L-L$
maximizing any linear form is the sum of the maximizing faces of $L$
and $-L$. An edge of this sum requires at least one of the two faces
to be a parallel edge, so the displayed bounds include all edge
half-planes of $D$.

For a nonempty compact $X$, abbreviate $w_f=w_f(X)$. The following
conditions each give a cover of $X$ by at most three translates
of $L_{a,b}$. They also apply after exchanging $x$ with $y$ and
$a$ with $b$, which exchanges $p$ and $q$.
\begin{enumerate}
\item If $b(2-a)\le1$ and $w_x,w_y,w_p\le1$, use the coordinate-box
  cover in \cref{app:box}.
\item If $w_y,w_p,w_q\le1$ and $w_x+w_y\le2$, use the
  coordinate-width sum cover in \cref{app:coordinate,app:reverse}.
\item If $a(2-b)\le1$, $w_x,w_y,w_p\le1$, and $w_x+bw_y+w_q\le3$,
  use the weighted-width cover in \cref{app:weighted}.
\item If $b(2-a)>1$, $ab<1/2$, $w_y,w_p,w_q\le1$, and
  $w_x+w_y+w_q\le3$, use the three-width sum cover
  in \cref{app:three}.
\end{enumerate}

\subsection{The geometry of the three copies}\label{sec:geometry}

A shifted copy $L+(u_0,v_0)$ admits exactly the points with
\begin{equation}\label{eq:facets}
 x\ge u_0,\qquad y\ge v_0,\qquad
 p\le1+au_0+v_0,\qquad q\le1+u_0+bv_0 .
\end{equation}
In the coordinate-width sum criterion, normalize $\min_X y=\min_X q=0$.
Then $0\le q\le1$, so a point to the left of $x=-k$ must have
$y\ge k/b$. The proof chooses $k\ge0$ so the copy starting at
$(-B,k/b)$ covers this left part, where $-B=\min_X x$.
The upper right copy begins at $(-k,H)$, where the height $H$ ensures
that its two upper allowances dominate the bounds on $p$ and $q$.
To cover the lower right part, with $y\le H$, the copy at $(R,0)$
starts far enough to the right that both its slanted inequalities hold.

When $R>-k$, the strip between $-k$ and $R$ below $H$ can still need
coverage (see \cref{fig:cuts}). Put $m=\min_X p$. Every point with
$x<R$ has $y\ge m-aR$. Raising the left copy to $(-B,m-aR)$
therefore keeps its lower edge below those points and relaxes its
upper inequalities. The quantitative task is to ensure that on the gap
the bounds $p\le aR+H$ and $q\le R+bH$ lie within the two enlarged
allowances in \cref{eq:raised}. This is the correction used in the
asymmetric coordinate-width argument. The three-width sum criterion
uses a related cut in which the upper bound on $q$ is $1-\epsilon$.
The slack $\epsilon$ lowers the height required by that facet.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=1pt,font=\small]
  \fill[black!9] (0,1.0) rectangle (2.6,2.75);
  \fill[black!15] (2.6,1.85) rectangle (7.3,2.75);
  \fill[black!9] (4.05,0) rectangle (7.3,1.85);
  \fill[black!30] (2.6,1.0) rectangle (4.05,1.85);
  \draw (0,0) rectangle (7.3,2.75);
  \draw (2.6,0) -- (2.6,2.75);
  \draw (4.05,0) -- (4.05,1.85);
  \draw (2.6,1.85) -- (7.3,1.85);
  \draw[dashed] (0,0.52) -- (2.6,0.52);
  \draw[densely dotted] (0,1.0) -- (4.05,1.0);
  \draw[->] (0.38,0.58) -- (0.38,0.94);
  \node[below left] at (0,0) {$-B$};
  \node[below] at (2.6,0) {$-k$};
  \node[below] at (4.05,0) {$R$};
  \node[left] at (0,0.52) {$k/b$};
  \node[left] at (0,1.0) {$m-aR$};
  \node[right] at (7.3,1.85) {$H$};
  \node at (1.3,1.98) {Left piece};
  \node at (4.95,2.30) {Upper right piece};
  \node at (5.69,0.85) {Lower right piece};
  \node at (3.32,1.42) {Gap};
\end{tikzpicture}
\caption{The cuts when $R>-k$ and $k/b\le m-aR<H$. The boxes mark
  regions of the partition in a schematic bounding rectangle. Raising
  the lower edge of the left copy from $k/b$ to $m-aR$ lets its two
  slanted sides reach the gap. The constraint $p\ge m$ excludes
  points of $X$ below the dotted level for $x<R$.}
\label{fig:cuts}
\end{figure}

\subsection{Allocation of the widths}\label{sec:allocate}

Call $f\in\N$ a violation for $X_i$ if $w_f(X_i)>1$. A color with
no violation is pairwise intersecting by \cref{eq:body}, and then
Karasev's theorem applies. If no color is covered by three copies,
each color must therefore have a violation. By \cref{eq:cross-width},
each of the four forms can be a violation in at most one color, so
at least two colors have a single violation. We record the possible pairs
after applying criterion 1 where its shape bound holds.
\begin{table}[tbp]
\centering
\caption{Single violations in two colors, assuming no three-copy cover.}
\label{tab:violations}
\begin{tabular}{@{}lll@{}}
\toprule
Shape bounds & Candidate pairs & Covering criteria used\\
\midrule
$a(2-b),b(2-a)\le1$ & $\{x,y\}$ & Coordinate-width sum\\
$b(2-a)>1$ & $\{x,y\}$ & Coordinate-width sum\\
$b(2-a)>1$ & $\{q,y\}$ & Weighted width\\
$b(2-a)>1$ & $\{q,x\}$ & Weighted width or three-width sum\\
\bottomrule
\end{tabular}
\end{table}

When both shape bounds hold, criterion 1 in both orientations
excludes a single violation in $p$ or $q$. The two singleton
violations must then be $x$ and $y$. In fact, this pair is impossible
for every shape. By summing \cref{eq:cross-width} for $x$ and $y$,
the coordinate-width sums of the two colors add to at most $4$.
Criterion 2 in the appropriate orientation covers the color whose
sum is at most $2$.

For the remaining shapes we may exchange coordinates and assume
$b(2-a)>1$. Since
\[
 a(2-b)+b(2-a)=2-2(1-a)(1-b)<2,
\]
we have $a(2-b)<1$. Criterion 1 in exchanged coordinates
excludes a singleton $p$. Thus the remaining pairs are $\{q,y\}$
and $\{q,x\}$ as in \cref{tab:violations}. The third color has
both remaining violations. A single remaining violation would
either be $p$ or produce the pair $\{x,y\}$. Write $X_q$ for
the singleton $q$ color and $X_*$ for the third color. Put
\[
 Z=w_x(X_q),\qquad Y=w_y(X_q),\qquad e=w_q(X_q)-1>0 .
\]
Since $p=aq+(1-ab)y$, widths are subadditive and
\cref{eq:cross-width} gives
\begin{equation}\label{eq:coupled}
 1<w_p(X_*)\le a(1-e)+(1-ab)(2-Y),
 \qquad e<1-b+\frac{1-ab}{a}(1-Y).
\end{equation}
If $ab\ge1/2$, then $(1-ab)/a\le b$, and
\[
 Z+bY+w_q(X_q)<Z+2\le3.
\]
If the second singleton is $y$, then $w_y(X_*)\le1$. Replacing
$2-Y$ by $1$ in \cref{eq:coupled} gives $e<1-b$, and
$Z+bY+w_q(X_q)<3$ follows from $Z,Y\le1$. In either case
criterion 3 covers $X_q$.

It remains to take $ab<1/2$ with a singleton $x$ color $X_x$.
By \cref{eq:cross-width} in $x,y,q$, the totals $w_x+w_y+w_q$
for $X_q$ and $X_x$ add to at most $6$. If the total for $X_q$
is at most $3$, then its weighted total $w_x+bw_y+w_q$ is at
most $3$, so criterion 3 applies. If the total for $X_x$ is at
most $3$, criterion 4 applies. This completes the proof of
\cref{thm:quad} for quadrilaterals without parallel sides.

\section{Quadrilaterals with parallel sides}\label{sec:parallel}

For a parallelogram, normalize $L$ to $[0,1]^2$. By
\cref{eq:cross-width}, each of the two coordinate widths exceeds
$1$ in at most one color. Some color therefore has both widths
at most $1$. The translate of the square whose lower corner is
at the coordinate minima of that color covers it.

For a trapezoid with exactly one pair of parallel sides, the
other two side lines meet at the apex of a wedge. Use the apex
as origin and the longer base endpoints as basis vectors. In
these coordinates the trapezoid is given by $x,y\ge0$ and
$1-c\le x+y\le1$ for some $0<c<1$. The affine map
$(x,y)\mapsto(x,1-x-y)$ gives
\[
 L=\{(x,y):x,y\ge0,\ x+y\le1,\ y\le c\}.
\]
Its widths in $x,y,x+y$ are $1,c,1$. Put
$T=\{(x,y):x,y\ge0,\ x+y\le1\}$. The triangle covering lemma
\cite[Lemma~6.1]{jms} says that if at least two of
$w_x,w_y,w_{x+y}$ are at most $1$ and all three sum to at most $3$,
then three translates of $T$ cover the set. Indeed, under an
affine map to the equilateral unit triangle each of the three
widths is multiplied by the altitude when measured normal to
the corresponding side.

By \cref{eq:cross-width}, two colors have $y$-width at most $c$.
If one of these colors exceeds $1$ in both other widths, the
second has both of those widths at most $1$ and meets the
triangle lemma. Otherwise each of the two colors has at least
two widths at most $1$. By \cref{eq:cross-width}, the sum of their
two totals is at most $4+2c\le6$, so one color meets the lemma.

For each copy $T+(u,v)$ in the resulting cover, let $S$ be the
nonempty set of points of the chosen color in that copy. Put
$m_x=\min_S x$ and $m_y=\min_S y$. We have $m_x\ge u$,
$m_y\ge v$, so the new copy $T+(m_x,m_y)$ still contains $S$.
The $y$-span of $S$ is at most $c$, so $L+(m_x,m_y)$ also
contains $S$. Discarding empty copies gives the required cover
and finishes the proof of \cref{thm:quad}.

\section{Corollaries for arbitrary planar convex sets}\label{sec:cor}

The following form of the half-lens property is related to
\cite[Lemma~14]{bonnet}. We include the section-width argument.

\begin{lemma}\label{lem:half}
Let $D\subset\R^2$ be an origin-symmetric compact convex set with
interior, and let $a_+-a_-\notin D$. If $z,z'$ belong to
$(a_-+D)\cap(a_++D)$ and lie on the same closed side of the line
through $a_-,a_+$, then $z-z'\in D$.
\end{lemma}

\begin{proof}
Use affine coordinates with $a_\pm=(\pm s/2,0)$, $s>0$, and apply
the linear part to $D$. Its horizontal sections have the form
$[-G(-t),G(t)]$ for $-h\le t\le h$, with $G$ concave. The
assumption gives $s>G(0)$. At height $t$ the lens section, if
nonempty, is $[-G(-t)+s/2,G(t)-s/2]$.

For two lens points with heights $0\le t_1\le t_2$, let
$d=t_2-t_1$. The horizontal difference, higher minus lower, lies
between $-G(-t_2)-G(t_1)+s$ and $G(t_2)+G(-t_1)-s$. The pairs
$(-d,0)$ and $(0,d)$ are intermediate arguments of
$(-t_2,t_1)$ and $(-t_1,t_2)$, respectively, with the same
totals as those endpoint pairs. Each pair of intermediate
arguments consists of complementary convex combinations, so
concavity bounds the endpoint sum by the intermediate sum.
When $t_1=t_2=0$ the two inequalities are identities.
Using $s>G(0)$ now gives a horizontal difference in
$[-G(-d),G(d)]$. Thus the difference vector belongs to $D$.
The lower half-plane follows by central symmetry of the lens.
\end{proof}

Consequently, a disjoint pair of translates from one color partitions
any other color into two pairwise-intersecting subfamilies according
to the side of the line through the pair's translation vectors.
Points on the line can be assigned to either side. If another color
has a disjoint pair, each of the two pairs strictly straddles the
line through the other pair. The two lines meet, and the
intersection lies in the relative interior of both segments.

\begin{corollary}\label{cor:small}
Let three finite nonempty cross-intersecting families consist of
translates of a fixed nonempty planar compact convex set. If one
family has at most five members, then some family can be pierced
by at most three points.
\end{corollary}

\begin{proof}
First suppose the convex set has interior, so $D=L-L$ has
interior. If a color other than the small color has a disjoint
pair, apply \cref{lem:half} to split the small color into two
pairwise-intersecting parts of sizes $r,n-r$ with $n\le5$.
Pierce each pair in a pairing within each part at an intersection
point and each leftover singleton at any of its points. This uses
at most $\lceil r/2\rceil+\lceil(n-r)/2\rceil\le3$ points. If
neither other color has a disjoint pair, Karasev's theorem
applies to either of them. If $K$ is a nondegenerate segment,
all cross differences are parallel to it, so all translation
vectors lie on one line parallel to $K$. By
\cref{eq:cross-width}, some color has span at most the length of
$K$ and is covered by one translate of $L$. If $K$ is a point,
all cross differences are zero.
\end{proof}

\begin{corollary}\label{cor:triple}
Let three finite nonempty cross-intersecting families consist of
translates of a fixed nonempty planar compact convex set. If one
family contains three pairwise disjoint members, the union of the
other two families can be pierced by at most three points.
\end{corollary}

\begin{proof}
If the convex set has interior, a disjoint pair in either of
the other colors would give a line properly crossing all three
segments joining the vectors of the disjoint triple. This is
impossible. In the noncollinear case a line can cross the
relative interiors of at most two triangle sides transversely.
In the collinear case it cannot cross both consecutive segments
transversely because their relative interiors are disjoint.
Thus each of the two other families is pairwise intersecting.
Together with cross-intersection, this makes their union
pairwise intersecting, and Karasev's theorem applies. For a
segment, use the common line established in the preceding
proof. The outer two vectors of a disjoint triple have
distance greater than twice the length of the segment, so no
translate can meet both. A point admits no disjoint triple
under cross-intersection.
\end{proof}

\appendix
\section{Affine normalization}\label{sec:normal}

Place one vertex at the origin and its neighbors at $(1,0)$ and
$(0,1)$. The opposite vertex $(u,v)$ has $u,v>0$ because the
axes are supporting edge lines, and $u+v>1$ because the
diagonal between the two unit vectors separates the two other
vertices. We can choose the origin so that $u,v\le1$.
If $u>1\ge v$, instead use the origin $(0,1)$ and basis
vectors $(u,v-1),(0,-1)$. The opposite vertex $(1,0)$ has new
coordinates $(1/u,1+(v-1)/u)$, both in $(0,1]$. When
$v>1\ge u$, exchange the axes and use the same argument.
If $u,v>1$, use origin $(u,v)$ and basis vectors toward
$(1,0)$ and $(0,1)$. The old origin has new coordinates
$(u/(u+v-1),v/(u+v-1))$, both in $(0,1)$.

In these coordinates set $a=(1-v)/u$ and $b=(1-u)/v$. Both are
in $[0,1)$ since $u+v>1$. The lines $ax+y=1$ and $x+by=1$
meet at $(u,v)$, and the two inequalities cut each nonnegative
axis at its unit vector. Thus the four half-planes in
\cref{eq:shape} describe the original quadrilateral. If either
$a$ or $b$ is zero, there is a pair of parallel sides. The case
without parallel sides therefore has $a,b>0$.

\section{Proofs of the covering criteria}\label{sec:covering-proofs}

Throughout this appendix, $L=L_{a,b}$ is given by \cref{eq:shape},
$0<a,b<1$, and $X$ is nonempty and compact. Write
\[
 s=ab,\qquad c=1-s,\qquad u=(1-b)/c,\qquad v=(1-a)/c.
\]
In particular $p=aq+cy$, $q=bp+cx$, $1-au=v$, and $1-bv=u$.
We use the membership inequalities in \cref{eq:facets} throughout.
Translating $X$ preserves the widths and the existence of a cover.

\subsection{Coordinate-box cover}\label{app:box}

If $b(2-a)\le1$, then every nonempty compact $X$ with $w_x,w_y,w_p\le1$ has a three-cover. Translate the two coordinate minima to zero. Write $m=\min_X p$, so $0\le m\le a$ by considering a point on $y=0$, and use $X\subset[0,1]^2$, $m\le p\le1+m$, and $q=bp+cx\le1+\ell$ with $\ell=b(1+m-a)$.

If $m<a/2$, set $r=\max(\ell,m/a)\le1/2$, and the shifts are $(r,0),(0,1/2),(0,0)$. The first covers $x\ge r$ since $ar\ge m$ and $r\ge\ell$. On $x<r,y\ge1/2$, we have $p\le1+m\le1+1/2$ and $q\le r+b\le1+b/2$. On $x<r,y\le1/2$, we have $p\le ar+1/2\le1$ and $q\le r+b/2\le1$.

If $m\ge a/2$, set $r=1/2$, $h=ar$, $t=m-h$, and $e=t/a$.
Then $0\le t\le h$ and $0\le e\le r$. Use shifts $(r,t)$, $(0,h)$,
and $(e,0)$. The first covers $x\ge r,y\ge t$, because $ar+t=m$
and $r+bt-\ell=cr-b(1-a)\ge0$. The second covers $x<r,y\ge h$,
because $p\le1+h$ and $q\le r+b\le1+bh$. Both inequalities
involving $b$ follow from $b(2-a)\le1$, which gives
$b(1-a)\le c/2$ and $c/2\le1-b$. For $x\ge r,y<t$, we have
$x\ge e$, $p\le a+t\le1+ae$, and $q\le1+bt\le1+e$. For $x<r,y<h$,
the lower bound $p\ge m$ implies $x\ge e$. Also,
$p\le ar+h=a\le1$ and $q\le r+bh\le1$. Both latter regions fit
the third copy. Swapping $x,y$ and $a,b$ gives a cover for
$w_x,w_y,w_q\le1$ under $a(2-b)\le1$.

\subsection{Coordinate-width sum under the shape bound}\label{app:coordinate}

If $a(2-b)\le1$, then every nonempty compact $X$ with $w_y,w_p,w_q\le1$ and $w_x+w_y\le2$ has a three-cover. Translate $X$ so that $\min_X y=\min_X q=0$, which is possible since $y,q$ are independent. Set $Y=\max_X y,\ d=1-Y,\ -B=\min_X x,\ U=\max_X x,\ m=\min_X p,\ \mu=\min(m,a+cY-1)$. Then
\begin{equation}\label{eq:strip-data}
\begin{gathered}
 0\le Y\le1,\qquad 0\le q\le1,\qquad 0\le B\le bY,\\
 0\le m\le\min(a,cY),\qquad m\le p\le1+\mu,\qquad U\le1+d-B .
\end{gathered}
\end{equation}
The bounds on $B$ follow from $x=q-by$ and a point attaining $q=0$. For $m$ use $p=aq+cy$ at points attaining $y=0$ and $q=0$. The upper $p$ bound uses both its width and $p\le a+cY$. Also $U\le1$ since $x=q-by$.

Put
\begin{equation}\label{eq:overlap}
\begin{gathered}
 t=\min\{v,(1-B)/b+m\},\qquad W=bt,\\
 A=B-(m+d)/a,\qquad C=B+bY-1-bm,\qquad \Delta=\max\{0,A,C\}.
\end{gathered}
\end{equation}
If $\Delta\le W$ and $\mu+a\Delta\le t$, use shifts $(0,0),(-\Delta,t),(-B,m)$. The middle shift covers every point with $x\ge-\Delta,\ y\ge t$ by $p\le1+\mu$, $q\le1$. For $x\ge0$, a point either has $p\le1$, and fits the zero shift, or satisfies $y>v$ by $p\le a+cy$, and fits the middle shift. For a point with $x<0$, we have $y\ge p\ge m$. If $p>1-aB+m$, then $ax>1-aB+m-Y$, hence $x>-A\ge-\Delta$, and $y\ge p>t$. Indeed, $1-aB\ge v$ if $B\le u$, while $(1-B)/b\le1-aB$ if $B\ge u$. Such a point is already covered. A remaining point thus has $x\ge-B,\ y\ge m,\ p\le1-aB+m$. Since $x<-\Delta$ or $y<t$, its upper bound on $q$ is $bY-\Delta$ or $bt$, respectively. Both bounds are at most $1-B+bm$ by \eqref{eq:overlap}, so the third shift covers it.

This overlap construction only uses the normalization and the two tested inequalities. For the rest of the proof, suppose the overlap conditions fail and use $a(2-b)\le1$. We first prove
\begin{equation}\label{eq:overlap-failure}
B\ge d,\qquad B\ge d+b\mu,\qquad B\ge ab u+(u-b)d.
\end{equation}
The third inequality implies $cB+bd\ge d+b\mu$ by $\mu\le a(1-b)-cd$ and $cu=1-b$. Consequently, whenever we prove $B\ge d/a$ and the third inequality, the other two follow from $B\ge d/a\ge d$, and $B-(cB+bd)=b(aB-d)\ge0$. We use $bv\ge ab u$ and $ab u\le b/2$, both equivalent to $a(2-b)\le1$, and $u\le1$.

\begin{itemize}
\item If $A>W$, then $B>d/a$ since $W>0$. When $t=v$, $B>bv+d/a\ge ab u+(u-b)d$. When $t=(1-B)/b+m$, the inequality is $2B>1+(1+ab)m/a+d/a$. The bound $B>(1+d)/2$ suffices for the third inequality, since the affine function $(1+d)/2-b/2-(u-b)d$ is nonnegative at the endpoints $d=0,1$, where it equals $(1-b)/2,1+b/2-u$.
\item If $C>W$, then $B>1-bY+bm$, so $B\ge d$ and $B\ge d+b\mu$ by $m\ge\mu$ and $1-bY\ge d$. Also $2bY>1$ by $B\le bY$, so $b>1/2$. When $t=v$, $B>bv+1-b+bd+bm\ge ab u+(u-b)d$ since $u-b\le b$. When $t=(1-B)/b+m$, we have $2B>2-bY+2bm$. Now $B>1-b/2+bd/2$ suffices for the third inequality, since the affine function $1-b+(3b/2-u)d$ is nonnegative at $d=0,1$, where it equals $1-b,1+b/2-u$.
\item Otherwise $\Delta\le W$ and $\mu+a\Delta>t$. Then $\mu>ct$. If $t=v$, this contradicts $\mu\le a(1-b)\le1-a=cv$. Hence $t=(1-B)/b+m$ and $t<\mu/c\le au-d$. This gives $B>1+bm-ab u+bd$ and $d<au$ since $t>0$. The difference $1+bm-ab u+bd-d/a$ is greater than $1-ab u-(1-b)=b-ab u\ge0$, using $(1/a-b)au=1-b$. For the third inequality the difference from $1-ab u+bd$ is $1-2ab u+(2b-u)d$, bounded below by $1-b+(2b-u)d$, whose endpoint values are $1-b,1+b-u$.
\end{itemize}

Use the two-cut shifts $(-B,k/b),(-k,0),(-k,H)$, where
\begin{equation}\label{eq:cuts}
k=\max\left\{0,\frac{B+bY-1}{2},\frac{b(aB+Y-1)}{1+ab}\right\},\qquad
H=\max\{k/b,\mu+ak\}.
\end{equation}
For $x\le-k$ the first shift works since $x\ge-B,\ y\ge k/b,\ q\le bY-k\le1-B+k,\ p\le Y-ak\le1-aB+k/b$. The last two inequalities are the second and third lower bounds on $k$ in \eqref{eq:cuts}. For $x\ge-k,\ y\ge H$, the third shift works because $p\le1+\mu\le1-ak+H$ and $q\le1\le1-k+bH$. It remains to verify $U+k+bH\le1,\ a(U+k)+H\le1$ for the second shift on $x\ge-k,\ y\le H$.

We have $B-2k\ge d$. For the zero term of $k$ use \eqref{eq:overlap-failure}, for the second term use $1-bY\ge d$, and for the third term use $B-2k=(cB+2bd)/(1+ab)\ge d$, since $B\ge d$ and $c+2b\ge1+ab$.

If $H=k/b$, then $U+2k\le1$. In the expression $a(1+d-B)+(a+1/b)k$ bounding $a(U+k)+H$, the zero and third terms of $k$ give bounds $a$ and $a+(a-1)d$, respectively. For the second term, the coefficient of $B$ is $(1/b-a)/2>0$. Substituting $B\le bY$ gives a bound $a(1+d)+Y-(a+1/b)/2\le1+(a-1/b)/2\le1$.

If $H=\mu+ak$, then $a(U+k)+H\le a+\mu\le a(2-b)\le1$. For $q$ we need $B-(1+ab)k\ge d+b\mu$. At the zero term of $k$ use \eqref{eq:overlap-failure}. At the third term the left side is $cB+bd$, which was bounded using \eqref{eq:overlap-failure}. At the second term we may assume $k>0$ and hence $b>1/2$, by $B+bY>1$. From \eqref{eq:strip-data} and \eqref{eq:overlap-failure} the difference between the two sides is at least
\[
\frac{cB+(1+ab)(1-bY)}2-d-b(a(1-b)-cd)
\ \ge\ \frac{c(1-b)}2+\frac{-1-ab+3b-ab^2}{2}d\ \ge\ 0.
\]
For the last inequality the coefficient of $d$ is at least $(1-b)(2b-1)/(2-b)$, obtained by using $a\le1/(2-b)$. This completes the proof of the cover in this orientation. Exchanging the coordinates uses $b(2-a)\le1$.

\subsection{Coordinate-width sum beyond the shape bound}\label{app:reverse}

Assume $a(2-b)>1$, $w_y,w_p,w_q\le1$, and $w_x+w_y\le2$. Use the normalization and bounds \eqref{eq:strip-data}.

First take $B<d$ in the range $s\ge1/2$ or $a(2-b)\le3/2$. Set
\[
r=\min\left\{m/a,\ (d-aB+m)/(2a),\ (1-B-bY+bm)/(1+s)\right\}.
\]
All three quantities are nonnegative because $B<d,\ d+bY\le1,\ m\ge0$. For $x\le r$ use the copy shifted by $(-B,m-ar)$. The lower $y$ bound follows from $p\ge m$, and the upper $p,q$ bounds follow from $p\le ar+Y,\ q\le r+bY$ and the second and third terms defining $r$. For $x\ge r$ split at $y=h=\max(0,\mu-ar)$, using shifts $(r,0),(r,h)$. Both meet the $q$ bound since $q\le1$, and the upper copy meets the $p$ bound by the definition of $h$. The lower copy meets the $p$ bound if $aU+h\le1+ar$. Since $U\le1$ follows from $q\le1,\ y\ge0$, it suffices that $\mu\le2ar$. This is immediate if the first or second term defines $r$, by $m\ge\mu,\ d-aB\ge0$. If the third term defines $r$, then $2ar\ge2a(1-b)Y/(1+s)\ge a(1-b)Y\ge\mu$, using $B<d$ and $\mu\le a+cY-1$. This covers $B<d$.

\subsubsection{General cut estimates}

Assume $B\ge d$. Use $k,H$ from \eqref{eq:cuts}, and put $l=k/b$.

Take the shifts
\begin{equation}\label{eq:shifted-cuts}
(-B,l),\qquad (R,0),\qquad (-k,H),\qquad
R=\max\{-k,\ U+bH-1,\ U+(H-1)/a\}.
\end{equation}
The first shift covers $x\le-k$ and the third covers $x\ge-k,\ y\ge H$, by the checks following \eqref{eq:cuts}. The second shift covers $x\ge R,\ y\le H$ by the definition of $R$. If $R=-k$ these pieces exhaust $X$. For $R>-k$, the following two bounds would suffice for the existing left shift to cover the gap
\begin{equation}\label{eq:gap-conditions}
R\le(m-l)/a,\qquad R+k\le b(Y-H).
\end{equation}
Since $R>-k$, the second inequality in \eqref{eq:gap-conditions} gives $b(Y-H)\ge R+k>0$, so $H<Y$. Also $y<l$ implies $x\ge(m-y)/a>(m-l)/a$. For the remaining points with $x<R,\ l\le y\le H$, the second inequality of \eqref{eq:gap-conditions} yields $q\le R+bH\le bY-k$ and
\[
 p\le aR+H\le Y-ak-(1-ab)(Y-H)\le Y-ak.
\]
These are the same upper bounds as for $x\le-k$, so the first shift covers those points as well.

For each of the three terms defining $k$, $k\le B/2$. For the second use $bY\le1$, and for the third use $2ab\le1+ab$ and $d\ge0$. Also $B-2k\ge d$. For the zero term use $B\ge d$, for the second term use $1-bY\ge d$, and for the third use $cB+2bd\ge(1+s)d$, which follows from $B\ge d,\ c+2b\ge1+s$. Also $k\le B/2\le bY/2$, and $U+2k\le1$. We will also use
\begin{equation}\label{eq:low-height}
a(U+k)+l\le1 .
\end{equation}
For the zero and third terms, substituting $U\le1+d-B$ gives the bounds $a$ and $a+(a-1)d$, respectively. For the second term the coefficient of $B$ after substituting this upper bound on $U$ is $(1/b-a)/2>0$. At $B=bY$ the resulting bound is $a(1+d)+Y-(a+1/b)/2\le 1+(a-1/b)/2\le1$.

If $H=l$, then $U+2k\le1$ and \eqref{eq:low-height} imply $R=-k$. For $H=\mu+ak$, write $R_q=U+bH-1$, $R_p=U+(H-1)/a$. By \eqref{eq:low-height}, $aR_p+l\le\mu\le m$. Since $U\le1+d-B$ and $\mu\le m$, the bound $aR_q+l\le m$ follows from
\begin{equation}\label{eq:gap-right}
a(d-B)+(a^2b+1/b)k\le0.
\end{equation}
For the zero term of $k$ this uses $B\ge d$. For the third term the expression equals $(a-1)d-ac k\le0$. For the second term, it suffices to consider $k>0$, so $b>1/2$ and $0\le d<d_*=1-1/(2b)$. The coefficient on $B$ is $c^2/(2b)>0$, so bound the expression at $B=b(1-d)$. It is affine in $d$, with value $a(d_*-1/2)\le0$ at $d=d_*$. At $d=0$ it is $(a^2b+1/b)(b-1/2)-ab$, a convex quadratic in $a$. The values at $a=1/(2-b)$ and $a=1$ are respectively
\[
\frac{(b-1)(3b^2-4b+2)}{b(2-b)^2},\qquad
\frac{(b-1)(2b^2-b+1)}{2b}.
\]
Both are nonpositive, since both quadratics in parentheses have positive leading coefficient and negative discriminant. The shape hypothesis puts $a$ between these endpoints. This proves \eqref{eq:gap-right} and the first bound in \eqref{eq:gap-conditions} when $R>-k$.

\subsubsection{The first shape range}

Suppose $s\ge1/2$ or $a(2-b)\le3/2$. The remaining case has $B\ge d$.
If $R=-k$ the cover is complete. Otherwise $H=\mu+ak$. For $R=R_q$ and $s\ge1/2$, use $R_q+k\le b(H-l)$ by $U+2k\le1$. Since $\mu\le cY-(1-a)$ and $k\le bY/2$, we have
\[
2H-l=2\mu+(2a-1/b)k\le(3/2-s)Y-2(1-a)\le Y.
\]
This gives the second bound in \eqref{eq:gap-conditions}, so the three original shifts suffice. In the remaining cases use the following change to the left shift.

Replace the left shift by $(-B,l')$ for $l'=m-aR\ge l$, by the first inequality of \eqref{eq:gap-conditions}, which uses no additional shape tests. For every $x<R$, the lower bound $p\ge m$ forces $y\ge l'$. At $x\le-k<R$, its lower $y$ bound follows from $p\ge m$, and it keeps both upper bounds because raising the shift increases both allowances. Keep the upper-right and lower-right shifts in \eqref{eq:shifted-cuts}. To cover the remaining points with $x<R,\ y\le H$, it suffices to check
\begin{equation}\label{eq:raised}
2aR+H\le1-aB+m,\qquad (1+s)R+bH\le1-B+bm.
\end{equation}
These are $aR+H\le1-aB+l'$ and $R+bH\le1-B+bl'$, respectively.

If $R=R_q$ and $s\le1/2$, substitute $R_q=U+bH-1$ and use $U\le1+d-B,\ H=\mu+ak,\ \mu\le m$. For the first inequality of \eqref{eq:raised} it then suffices that $2ad-aB+a(1+2s)k+2s\mu\le1$. Because $B\ge d+2k,\ 1+2s\le2$, its left side is at most $ad+2s\mu\le ad+2scY\le1$. For the second it suffices that $(1+s)d-sB+b(1+s)\mu+s(2+s)k\le1$. Its left side is at most $d+b(1+s)\mu+s^2 k$ by $B\ge d+2k$. Using $k\le bY/2,\ \mu\le cY$, this is at most $d+b(1-s^2/2)Y\le1$.

For $R=R_p$, the following estimates first treat $s\ge1/2$ or $a(2-b)\le3/2$. Substitute $R_p=U+(H-1)/a,\ H=\mu+ak$, and use $U\le1+d-B,\ \mu\le m$. The first inequality in \eqref{eq:raised} follows from
\begin{equation}\label{eq:raised-p}
2a+2ad-aB+3ak+2\mu\le3 .
\end{equation}
The second follows from
\begin{equation}\label{eq:raised-q}
as+a(1+s)d-asB+a(1+2s)k+(1+s)(\mu-1)\le0.
\end{equation}
For \eqref{eq:raised-p}, for each active term of $k$, replace $\mu$ by $c(1-d)-(1-a)$. If $k=0$, use $B\ge d$. For the second term the coefficient of $B$ is $a/2$, so use $B\le b(1-d)$. For the third term the coefficient is $a(2s-1)/(1+s)$, so use $B\le b(1-d)$ when $s\ge1/2$ and $B\ge d$ otherwise. The resulting expression is affine in $d\in[0,1]$. Its endpoint values are

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Term of $k$ & $d=0$ & $d=1$ \\
\midrule
Zero & $4a-2s$ & $5a-2$ \\
Second & $5a/2$ & $9a/2-2$ \\
Third, $s\ge1/2$ & $4a-3s/(1+s)$ & $6a-2-3s/(1+s)$ \\
Third, $s<1/2$ & $4a-2s$ & $6a-2+[a(2s-1)-3s]/(1+s)$ \\
\bottomrule
\end{tabular}
\end{center}

For $s\ge1/2$ use $a\le1$ and $3s/(1+s)\ge1$. For $s<1/2$ use $4a-2s=2a(2-b)\le3$ and bound the last entry by its value 3 at $a=1$, since its coefficient of $a$ is positive. The other entries are at most 3 by $a\le1$. For \eqref{eq:raised-q}, use the same substitution for $\mu$. If $k=0$, use $B\ge d$. If $k$ is either other term, the coefficient of $B$ is nonnegative, respectively $a/2$ and $as^2/(1+s)$, so use $B\le b(1-d)$. The endpoint values are

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Term of $k$ & $d=0$ & $d=1$ \\
\midrule
Zero & $a(1+2s)-(1+s)^2$ & $2(a-1)(1+s)$ \\
Second & $-a/2+(1+s)(a-1)$ & $-a/2+2(a-1)(1+s)$ \\
Third & $(a-1)(1+2s)-s^2/(1+s)$ & $(a-1)(2+3s)-s^2/(1+s)$ \\
\bottomrule
\end{tabular}
\end{center}

All entries are nonpositive by $a\le1$. Thus \eqref{eq:raised} holds in this range.

\subsubsection{The range of stronger asymmetry}

It remains to treat $a(2-b)>3/2$, which implies $b<1/2$. Set $s=ab<1/2$ and $c=1-s$.

First suppose $m+d\ge aB$, which includes $B<d$. Use a vertical cut at
$r$ and split the right piece horizontally.
\begin{equation}\label{eq:vertical-cut}
r=\max\{0,(aU+\mu-1)/(2a)\},\quad h=\max\{0,\mu-ar\},\qquad
(-B,m-ar),\ (r,0),\ (r,h).
\end{equation}
We verify the left copy on $x\le r$. Its lower $y$ bound follows from $p\ge m$. Its upper $p,q$ bounds follow from $p\le ar+Y,\ q\le r+bY$ if
\[
2ar\le d-aB+m,\qquad (1+s)r\le1-B-bY+bm .
\]
For the first bound, the right side is nonnegative. When $r>0$, use $a(U+B)\le1+d$ and $\mu\le m$. The right side of the second is positive since $B\le bY$ and $2b<1$. If $r>0$, multiply the second inequality by $2a$. The left side minus the right side is at most
\[
\begin{aligned}
 &(1+s)(a-1)+(1+s)ad+caB+c\mu-2a+2sY\\
 &\qquad\le-2+(1+s)ad+caB+(1+s^2)Y\\
 &\qquad\le-2+(1+s)(ad+Y)\le s-1<0 .
\end{aligned}
\]
These bounds use $U+B\le1+d,\ m\ge\mu,\ \mu\le a+cY-1,\ aB\le sY$, and $ad+Y\le1$, in order. For $x\ge r$, both right copies meet the $q$ bound by $q\le1$ and $r,h\ge0$. The upper copy covers $y\ge h$ by $p\le1+\mu\le1+ar+h$. The lower copy covers $y\le h$ by $p\le aU+h\le1+ar$. For the latter bound, if $h=0$, use $U\le1$, and if $h>0$, use $2ar\ge aU+\mu-1$.

Now suppose $m+d<aB$. In particular $B>d$. Use the notation $k,H,l,R,R_p,R_q$ from \eqref{eq:cuts} and \eqref{eq:shifted-cuts}. Since $B+bY\le2b<1$ and $aB-d>m\ge0$, $k=b(aB-d)/(1+s)$ is the third term in \eqref{eq:cuts}, with $0<k\le B/3$. The general cut estimates apply. If $R=-k$, use the three shifts in \eqref{eq:shifted-cuts}. Otherwise $H=\mu+ak$. For $R=R_q$, use the raised shift and its estimates for $s\le1/2$.

If $R=R_p$, the substitutions for the raised left shift show that \eqref{eq:raised-p} and \eqref{eq:raised-q} suffice. Here $\mu\le m<aB-d$. The left side of \eqref{eq:raised-p} is bounded above by
\[
2a-2(1-a)d+aB(1+4s)/(1+s)
\le 2+s(1+4s)/(1+s)\le3 ,
\]
using $k\le sB/(1+s)$, $aB\le s$, and $4s^2\le1$. After substituting $\mu\le aB-d$, the left side of \eqref{eq:raised-q} is at most
\[
as+(a-1)(1+s)d+aB+a(1+2s)k-(1+s)
\le (5/3)s-1<0 .
\]
For the last bound use $a\le1,\ aB\le s,\ ak\le s/3,\ 1+2s\le2$. This proves the two upper bounds and completes the cover.

\subsection{Weighted-width cover}\label{app:weighted}

Suppose $a(2-b)\le1$, and let $X$ be nonempty compact with $w_x,w_y,w_p\le1$. Translate the coordinate minima to zero. Write $Z=\max_X x,\ Y=\max_X y,\ m=\min_X p,\ n=\min_X q,\ P=\max_X p,\ Q=\max_X q$. Then $Z,Y\le1$, $m\le aZ$ by a point on $y=0$, $n\le bY$ by a point on $x=0$, and $P\le1+m$. If
\begin{equation}\label{eq:weighted}
Z+bY+w_q(X)\le3,
\end{equation}
then $X$ has a three-cover. Let
\begin{equation}\label{eq:weighted-shift}
\begin{gathered}
 h=\max\left\{0,\ \frac{a(1-bY)+Y-1}{c},\
 \frac{m-a(1-bY)}{1+ab},\ \frac{n-1+bY}{2b}\right\},\\
 S=1-bY+bh .
\end{gathered}
\end{equation}
Set
\[
E=\max\{0,(m-h)/a,n-bh\},\qquad
T=\max\{0,P-1-aS,(Q-1-S)/b\}.
\]
The last three lower bounds on $h$ in \eqref{eq:weighted-shift} express $aS+Y-1\le h$, $(m-h)/a\le S$, and $n-bh\le S$, respectively. At $h=Y/2$, we have $aS+Y-h=a+cY/2\le1$ by $a(2-b)\le1$, $(m-h)/a\le 1-h/a\le S$, and $n-bh\le bh\le S$. Each condition is a lower bound on $h$ because $c,1+s,2b>0$. Thus the chosen $h$ lies in $[0,Y/2]$ and $E\le S$.

The shifts $(S,T),(0,h),(E,0)$ give a cover if $Z+bT\le1+E$. For $x\ge S,\ y\ge T$ this follows from the first copy's upper allowances defining $T$. For $x<S,\ y\ge h$ use $aS+Y-1\le h$ and $S+bY-1=bh$ for the second copy. On $x<S,\ y<h$ we again have $x\ge E$ by the two lower-form bounds, and $p\le aS+h\le a+cY/2\le1,\ q\le S+bh\le1$. For $x\ge S,\ y<T$, use the third copy. In this region $x\ge E$ and $q\le Z+bT$. For the $p$ bound we verify $T\le1-a+aE$. Indeed $m-aE\le h$, $h\le1-a+aS$ since $ch\le cY/2\le1-abY$, and $h\le S/b$ since $bY\le1$. The $P$ term of $T$ is at most $m-aS\le1-a+aE$. Since $Q\le b(1+m)+c$ by $q=bp+cx,\ x\le1$, the $Q$ term of $T$ is at most $m+1-a-S/b\le 1-a+aE$. The zero term also satisfies the bound as $a<1$ and $E\ge0$. Now $p\le a+T\le1+aE$.

We verify $Z+bT\le1+E$ on each term defining $T$. For zero this is $Z\le1+E$. For the $Q$ term, $n-E\le bh$ gives
\[
Q-1-S-E = w_q(X)-1-S+n-E\le w_q(X)-2+bY\le1-Z .
\]
For the $P$ term, first suppose the maximum in \eqref{eq:weighted-shift} is attained by zero or the first fraction. Then $h\le aS$, since either $h=0$ or $h=aS+Y-1$ with $Y\le1$. For $m\le h$ we have $b(m-aS)-E\le0$, and for $m>h$ we have $b(m-aS)-E\le b(h-aS)+(b-1/a)(m-h)\le0$. Thus $b(P-1-aS)\le E$. If the maximum is attained by either of the other fractions, one term of $E$ equals $S$, so $E=S$. Also $m\le aS+h$, whence $b(P-1-aS)\le bh\le S=E$. This proves \eqref{eq:weighted} suffices.

\subsection{Three-width sum cover}\label{app:three}

Suppose $0<a,b<1,\ b(2-a)>1,\ s=ab<1/2$. Then $a(2-b)<1$. Every nonempty compact set $X$ with $w_y,w_p,w_q\le1$ and $w_x+w_y+w_q\le3$ has a three-cover.

Set $c=1-s,\ u=(1-b)/c,\ v=(1-a)/c$, so $u<1/2<b$. Normalize $\min y=\min q=0$. Write $Y=\max y,\ d=1-Y,\ -B=\min x,\ U=\max x,\ m=\min p$, and $J=\max q,\ \epsilon=1-J$. We have
\begin{equation}\label{eq:short-q}
\begin{gathered}
 0\le B\le bY,\qquad U\le J,\qquad m\ge0,\qquad U+B\le1+d+\epsilon,\\
 p\le1+\mu,\qquad \mu=\min\{m,aJ+cY-1\}.
\end{gathered}
\end{equation}
The first two bounds follow from $x=q-by$ and a point attaining $q=0$. The next three follow from $p=aq+cy$, the three-width sum, and $w_p\le1$. In particular $\mu+a\epsilon\le a(1-b)-cd=c(au-d)$.

Use $t,A,C,\Delta$ from \eqref{eq:overlap}. The overlap cover $(0,0),(-\Delta,t),(-B,m)$ works whenever
\begin{equation}\label{eq:relaxed-overlap}
\Delta\le bt+\epsilon,\qquad \mu+a\Delta\le t .
\end{equation}
The middle copy now uses $q\le J=1-\epsilon$, so its $q$ allowance requires $\Delta\le bt+\epsilon$. The other overlap checks in \cref{app:coordinate} use $q\le1,\ p\le1+\mu,\ p\le a+cy$, and the definitions of $t,A,C,\Delta$, all of which still hold. If $B<d$, then $A<0,\ C<0$ since $d+bY\le1$, and $\Delta=0$. In this case $\mu\le a(1-b)\le cv\le v$ and $\mu\le m<(1-B)/b+m$, so \eqref{eq:relaxed-overlap} holds. Therefore a failure of \eqref{eq:relaxed-overlap} gives $B\ge d$.

For $B\ge d$ let $k$ be as in \eqref{eq:cuts}, and use
\begin{equation}\label{eq:short-q-shifts}
H=\max\{0,(k-\epsilon)/b,\mu+ak\},\qquad
(-B,k/b),\ (-k,0),\ (-k,H).
\end{equation}
The left copy covers $x\le-k$ by the checks following \eqref{eq:cuts}. The upper-right copy covers $x\ge-k,\ y\ge H$ by $p\le1+\mu\le1-ak+H$ and $q\le J\le1-k+bH$. To bound the lower-right piece $x\ge-k,\ y\le H$, use $k\le B/2$ and $B-2k\ge d$ from the respective active-term calculations following \eqref{eq:shifted-cuts}. Also,
\begin{equation}\label{eq:short-q-height}
a(1+d-B)+(a+1/b)k\le1 .
\end{equation}
For the zero and third terms of $k$, the left side is at most $a$ and $a+(a-1)d$, respectively. For the second term its coefficient on $B$ is $(1/b-a)/2>0$, and at $B=bY$ its value is $a(1+d)+Y-(a+1/b)/2\le1$.

If $H=0$, then $k\le\epsilon$, and $q\le J\le1-k$ and $p\le a(U+k)-ak\le1-ak$ by $U+k\le J+k\le1$. If $H=(k-\epsilon)/b\ge0$, then $U+k+bH=U+2k-\epsilon\le1$ by \eqref{eq:short-q}. Also $a(U+k)+H\le1+(a-1/b)\epsilon\le1$ by \eqref{eq:short-q-height}. These bounds put the piece in $(-k,0)+L_{a,b}$.

For the remaining height $H=\mu+ak$, the $p$ bound follows from
\[
a(U+k)+H\le a(1+\epsilon)+\mu\le a(2-b)\le1.
\]
If $k\le\epsilon$, the $q$ bound follows directly from $q\le J\le1-k$. If $k>\epsilon$, it suffices to prove
\begin{equation}\label{eq:short-q-final}
B-(1+s)k \ \ge\ d+\epsilon+b\mu ,
\end{equation}
since $U+k+bH=U+(1+s)k+b\mu$. In this branch $\epsilon<k\le B/2\le b/2<1/2$. We claim $B>\epsilon+s u$.

If $A>bt+\epsilon$ or $C>bt+\epsilon$ and $t=v$, then $B>\epsilon+bv\ge\epsilon+s u$. Here $bv\ge s u$ is equivalent to $a(2-b)\le1$, and $m,d\ge0,\ bY\le1$ bound the other terms in $A,C$. If $t=(1-B)/b+m$, then $A>bt+\epsilon$ implies $2B>1+\epsilon+(1+s)m/a+d/a$, and $C>bt+\epsilon$ implies $2B>2+\epsilon-bY+2bm$. Both imply $B-\epsilon>(1-\epsilon)/2>1/4>s u$. Otherwise $\Delta\le bt+\epsilon$ and $\mu+a\Delta>t$, so $ct<\mu+a\epsilon\le c(au-d)\le cv$. Thus $t=(1-B)/b+m<au-d$, which gives $B>1+bm-s u+bd$. Then $B-\epsilon>1/2-s u>s u$, proving the claim in all cases.

If the third term defines $k$, the left side of \eqref{eq:short-q-final} is $cB+bd$. The claim and $c s u=s(1-b)$ give $cB+bd\ge c\epsilon+s(1-b)+bd$. Meanwhile $d+\epsilon+b\mu\le c\epsilon+s(1-b)+(1-bc)d$. The former is at least the latter since $b(1+c)>1$, which follows from $b(2-a)>1$ and $s<a$. If the second term defines $k$, the difference of the two sides of \eqref{eq:short-q-final} is at least
\[
\begin{aligned}
 &\tfrac12[cB+(1+s)(1-bY)]-d-s(1-b)+bc d-c\epsilon\\
 &\qquad\ge c(1-b)+(b-1+bc)d .
\end{aligned}
\]
Here $\mu\le a(1-b)-cd-a\epsilon$ gives the first line, and $\epsilon<k=(B+bY-1)/2$ gives the second. The affine expression on the second line is nonnegative on $[0,1]$ because its endpoint values are $c(1-b)$ and $b-s$. The zero term cannot define $k>\epsilon$. Thus \eqref{eq:short-q-final} holds, and the lower-right copy completes the cover.

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}